\documentclass{article}

\usepackage{arxiv}
\usepackage{paper}
\RequirePackage{amsthm}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\usepackage{xstring}
\newcommand{\rev}{014d179eb941ca8cfafb9bc19673000f123ec3fdb7835377cf3ffc80bf0508c3}

\newcommand{\N}{\mathbb N}
\newcommand{\Z}{\mathbb Z}

\title{Integrally and solvably equivalent core-free subgroups need not be isomorphic}

\author{Yifeng Li\,\orcidlink{0009-0001-3340-8104}\\
  Department of Information Engineering and Computer Science\\
  University of Trento, Trento, Italy\\
  \texttt{yifeng.li@studenti.unitn.it}}

\date{}

\renewcommand{\shorttitle}{Equivalent core-free subgroups need not be isomorphic}

\hypersetup{
  pdftitle={Integrally and solvably equivalent core-free subgroups need not be isomorphic},
  pdfauthor={Yifeng Li},
  pdfsubject={We prove that there are a natural number N and subgroups H\_1, H\_2 of the symmetric group S\_N that are not isomorphic, have trivial normal cores, are integrally equivalent, that is, the permutation modules Z[S\_N/H\_1] and Z[S\_N/H\_2] are isomorphic, and are solvably equivalent, that is, the K-sets S\_N/H\_1 and S\_N/H\_2 are isomorphic for every solvable subgroup K of S\_N. This answers negatively a question of Karshon, Lubotzky, McReynolds, Reid and Shusterman and a question of Sutherland. The statement is proved in Lean 4.},
  pdfkeywords={permutation modules, integral equivalence, solvable equivalence, coset equivalence, symmetric groups, normal core, formal verification}
}

\begin{document}
\maketitle

\begin{abstract}
We prove that there are a natural number $N$ and subgroups $H_1$, $H_2$ of the symmetric group $S_N$ that are not isomorphic, have trivial normal cores, are integrally equivalent, that is, the permutation modules $\Z[S_N/H_1]$ and $\Z[S_N/H_2]$ are isomorphic, and are solvably equivalent, that is, the $K$-sets $S_N/H_1$ and $S_N/H_2$ are isomorphic for every solvable subgroup $K$ of $S_N$. This answers negatively a question of Karshon, Lubotzky, McReynolds, Reid and Shusterman and a question of Sutherland. The statement is proved in Lean~4.
\end{abstract}


This note registers the theorem of batch \texttt{B0100} of \cite{clarelab2026math}. It concerns
pairs of subgroups of a finite group whose permutation modules over $\Z$ are isomorphic. The
theorem below states exactly what its Lean statement states.

\section{Statements}\label{sec:statements}

Let $G$ be a group and $H$ a subgroup of $G$. We write $G/H$ for the set of left cosets of $H$, on
which $G$ acts by left multiplication, and $\Z[G/H]$ for the free abelian group on $G/H$ with the
induced linear action of $G$. The \emph{normal core} of $H$ is the largest normal subgroup of $G$
contained in $H$. Two subgroups $H_1$, $H_2$ of $G$ are \emph{integrally equivalent} if there is a
$G$-equivariant isomorphism of abelian groups $\Z[G/H_1]\to\Z[G/H_2]$, and \emph{solvably
equivalent} if for every solvable subgroup $K$ of $G$ there is a bijection $e\colon G/H_1\to G/H_2$
with $e(kz)=k\,e(z)$ for all $k\in K$ and $z\in G/H_1$. For $N\in\N$ let $S_N$ be the group of
permutations of $\{0,\dots,N-1\}$.

\begin{theorem}[Integrally and solvably equivalent core-free subgroups need not be isomorphic]\label{thm:main}
There are $N\in\N$ and subgroups $H_1$, $H_2$ of $S_N$ such that $H_1$ and $H_2$ are not isomorphic
as groups, the normal cores of $H_1$ and $H_2$ in $S_N$ are trivial, and $H_1$ and $H_2$ are
integrally equivalent and solvably equivalent.
\end{theorem}

\section{Earlier work}\label{sec:earlier}

\cite[Theorem~1.6, p.~2]{KLMRSLifts} answers negatively the question of Prasad, recorded there
as Question~1.5, whether $\Z$-coset equivalent subgroups of a finite group are necessarily
isomorphic; $\Z$-coset equivalence \cite[p.~2]{KLMRSLifts} is integral equivalence in the sense
above. The pair given after that theorem consists of the preimages of two non-conjugate $\Z$-coset
equivalent subgroups of $\mathrm{PSL}(2,29)$ under a surjective homomorphism from a finite group.
\cite[Question~1.7, p.~2]{KLMRSLifts} asks whether $\Z$-coset equivalent subgroups of a finite
group $G$ that contain no non-trivial normal subgroup of $G$ are necessarily isomorphic, and
\cite[Question~4.1, p.~15]{SutherlandSAE} asks whether solvably equivalent subgroups of a finite
group are necessarily isomorphic; property~(iii) of \cite[Definition~3.5, p.~11]{SutherlandSAE}
asks that the right coset spaces of $H_1$ and $H_2$ be isomorphic as $K$-sets for every solvable
subgroup $K$. \Cref{thm:main} answers both questions negatively,
with one pair of subgroups of a symmetric group.

\section{Lean}\label{sec:lean}

{\raggedright The formal proof is in the directory \path{batches/B0100} of \cite{clarelab2026math} at commit
\href{https://github.com/clareLab/math/tree/\rev/batches/B0100}{\texttt{\rev}}. The file
\path{batches/B0100/B0100/Statements/Main.lean} defines integral and solvable equivalence as
\texttt{B0100.IntegrallyEquivalent} and \texttt{B0100.SolvablyEquivalent} and the statement of
\cref{thm:main} as the proposition \texttt{B0100.Statements.CoreFreeEquivalentNonIsomorphic}. The
file \path{batches/B0100/B0100/Verify.lean} proves it as the theorem \texttt{B0100.R0233} and
prints its axioms; the build reports that \texttt{B0100.R0233} depends on the axioms
\texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound}. The batch is built with Lean~4 version~4.36.0 and Mathlib
at commit \texttt{fc4f59e577feb1a4956671bc04ac18aaaf8cd842}.\par}

\section*{Disclosure on AI Use}

AI systems were used in this work under the author's direction. The proofs were found and
formalised in Lean~4 with large language models, and the Lean kernel checked every formalised
statement. The text was drafted with Claude (Anthropic) from the formal proofs, and the literature
search and the reference list were prepared with its assistance. The author assumes responsibility
for all content.

\printbibliography

\end{document}